\documentclass[a4paper,11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,geometry,xcolor,fancyhdr,hyperref}
\definecolor{ink}{RGB}{19,46,70}
\definecolor{teal}{RGB}{0,102,89}
\definecolor{rulegray}{RGB}{160,183,189}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},
pdftitle={Integer domination roots through minus sixteen and sharp component bounds}}
\fancypagestyle{opening}{\fancyhead{}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{teal}#1}\quad}
\newcommand{\Q}{\mathcal Q}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\DeclareMathSizes{10}{10}{8}{7}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{teal}\textsc{Research note \enspace / \enspace MSC 05C31, 05C69}}\par
\vspace{7pt}
\noindent{\LARGE\bfseries\color{ink}Integer domination roots through $-16$\\[4pt] and sharp component bounds\par}
\vspace{6pt}
\noindent{\color{ink}Project initiator \raisebox{-2bp}{\includegraphics[height=12bp]{name.pdf}} (boring)
\quad\textbar\quad AI-generated with \textbf{OpenAI Codex}}\par
\noindent{\color{teal}\rule{\linewidth}{0.8pt}}
\begin{quote}\small
\textbf{Abstract.} We give connected graphs with domination roots $-12$, $-14$ and
$-16$. We determine the possible rational roots in $[-17,\infty)$ and realize
every multiset drawn from $-2,-4,\ldots,-16$ as the complete multiset of
nonzero rational roots of a connected graph of every sufficiently large order.
For each of the seven targets from $-4$ to $-16$ we also minimize the largest
component left after deleting a vertex adjacent to a leaf. The finite certificates
use graphs on at most ten vertices and exact integer arithmetic.
\end{quote}

\sect{Two questions about domination roots}
A set $S$ dominates a finite simple graph $G$ if $N_G[S]=V(G)$, where $N_G[S]$
is the union of the closed neighborhoods of vertices in $S$. Put
$D_G(x)=\sum_{S\text{ dominates }G}x^{|S|}$. All graphs here are nonempty.
Alikhani's conjecture restricted integer roots to $0$ and $-2$. Alikhani and
Griswold \cite{AG} disproved it at $-4$ and asked about further integers.
MathArena \cite{MA} exhibited $-6$ and $-8$. Poonacha \cite{P} reached $-10$
and prescribed multiplicities at $-4,-6,-8,-10$. See also Schubr \cite{S}.

For $q\in\Q=\{4,6,8,10,12,14,16\}$, consider connected graphs $G$ with
$D_G(-q)=0$ and a distinguished vertex $c$ adjacent to at least one leaf.
Define $b(q)$ as the minimum, over these pairs $(G,c)$, of the largest
component order of $G-c$.
\begin{thm}\label{main}
The values of $b(q)$ are given below. Each minimum is attained by a graph
$G_q$ of the indicated order $n_q$ whose only nonzero rational root is $-q$,
with multiplicity one.
\end{thm}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$q$&4&6&8&10&12&14&16\\
\midrule
$b(q)$&5&6&8&7&9&10&8\\
$n_q$&59&1,061&712&5,217&28,966&313,438&69,272\\
\bottomrule
\end{tabular}
\end{center}
The orders $n_q$ are upper bounds. The minima concern component orders
only. In particular, a larger target can require \emph{smaller} components.
The existence and isolation proofs occupy Sections~2--3. Sections~4--5
establish optimality. We leave the unrestricted set of possible roots open.

\lead{Why isolation matters.} Prescribing a root at $-14$ alone does not
control whether $-2$ occurs as well. We rule out \emph{every} additional
nonzero rational root of each witness, including those outside the interval
under study. This permits arbitrary multiplicities, including zeros, while
keeping the graph connected and its diameter bounded by eleven.

\newpage
\sect{Building and checking the seven graphs}
For each component $H$ of $G-c$, let $A=N_G(c)\cap V(H)$, a nonempty
set. Call $(H,A)$ a branch. A singleton branch is a leaf. For a branch put
\[
 P_{H,A}(x)=\sum_{S\subseteq V(H),\;N_H[S]\cup A=V(H)} x^{|S|}.
\]
Write $D_i=D_{H_i}$ and $P_i=P_{H_i,A_i}$ for the nonsingleton types.
Given $k\ge1$ leaves and $m_i$ disjoint copies of type $i$, add the vertex
$c$ and its specified incident edges. This is the central-vertex construction
used in \cite{MA,P,S}.
\begin{lem}\label{split}
The resulting graph is connected and its polynomial is
\begin{equation}\label{identity}
 F(x)=x(1+x)^k\prod_i P_i(x)^{m_i}+x^k\prod_i D_i(x)^{m_i}.
\end{equation}
\end{lem}
\begin{proof}
Every component meets a neighbor of $c$. When $c$ is chosen the leaves are
free and $A_i$ is already dominated in each copy. When $c$ is omitted,
all leaves must be chosen, so $c$ is dominated and each copy must dominate
itself. In each case the remaining choices are independent.
\end{proof}
If the local values are nonzero, put $R_i=P_i(-q)/D_i(-q)$. The root test is
\begin{equation}\label{root}
 q\left(\frac{q-1}{q}\right)^k \prod_i R_i^{m_i}=1.
\end{equation}
Indeed, the first term in \eqref{identity} divided by the second is the
negative of the left side. Appendix~A gives every input to the following
finite calculation. The largest subset loop for any one type has length $1024$.

\lead{Exact verification.} For each row form $U(0)=0$ and
$U(s)=U(s-2^j)\mathbin{\mathrm{OR}}N_H[j]$, where $j$ indexes the lowest
set bit of $s$. For every $s$, add $(-q)^{|s|}$ to $d$ if $U(s)$ is full
and to $p$ if $U(s)\mathbin{\mathrm{OR}}A$ is full, starting with $d=p=0$.
Here $|s|$ counts set bits. This gives $d=D_i(-q)$ and $p=P_i(-q)$.
Both are nonzero in every row. With $g_i=\gcd(|p_i|,|d_i|)$ the signed integers
\[
 (q-1)^k\prod_i(p_i/g_i)^{m_i}
 \quad\text{and}\quad q^{k-1}\prod_i(d_i/g_i)^{m_i}
\]
agree for each graph. Their absolute bit lengths appear on the next page.

\lead{A small instance.} For $q=4$, each of the six types occurs twice
and $k=2$. The first type is a $4$-cycle with two adjacent attachment vertices.
Its two counts at $-4$ are $d=96$ and $p=88$. In row order we get
\[
 \frac{11}{12}\frac{10}{11}\frac{17}{19}\frac{57}{61}
 \frac{16}{17}\frac{61}{60}=\frac23,\qquad
 4\left(\frac34\right)^2\left(\frac23\right)^2=1.
\]
The other six cases use exactly the same test.

\newpage
\sect{Excluding every additional rational root}
Every $D_G$ is monic with nonnegative integer coefficients. Its rational
roots are integers and none is positive. The number of ordered pairs
$(X,Y)$ with $Y\subseteq V(G)\setminus N_G[X]$ equals
$\sum_X 2^{|V(G)\setminus N_G[X]|}$. Swapping the two sets pairs all terms
except $(\varnothing,\varnothing)$. The count is odd and, modulo two, equals
the number of dominating sets. Hence $D_G$ cannot vanish at an odd integer.

For $n=|V(G)|$ and $t\ge2n$, the lower terms of $D_G(-t)$ have absolute
sum at most $(1+t)^n-t^n\le(e^{1/2}-1)t^n<t^n$. Thus we need only test
even $t$ in $[2,2n)$. Starting with this list, keep only $t$ with
$F(-t)\equiv0\pmod r$, using \eqref{identity} for successive moduli
$101,103,107,109,113,127,131,137$. Each resulting singleton is $\{q\}$.
For $M=1009$, $F(M-q)\equiv M F'(-q)\pmod{M^2}$ by the binomial theorem.
This gives the nonzero derivative residues below.

\begin{center}\small
\begin{tabular}{@{}r r r r r l@{}}
\toprule
$q$&$k$&Types&Bits&$F'(-q)\bmod M$&Successive survivor counts\\
\midrule
4&2&6&57&832&4, 1\\
6&3&12&1,668&407&74, 7, 1\\
8&21&14&1,193&625&93, 12, 1\\
10&44&32&11,302&540&620, 78, 10, 1\\
12&165&24&57,647&758&1147, 111, 9, 1\\
14&2166&40&780,461&219&43448, 5059, 559, 74, 8, 3, 2, 1\\
16&160&44&188,839&459&10288, 1696, 210, 34, 6, 1\\
\bottomrule
\end{tabular}
\end{center}
\begin{cor}\label{interval}
The rational numbers in $[-17,\infty)$ occurring as domination roots
are exactly $0,-2,-4,-6,-8,-10,-12,-14,-16$.
\end{cor}
\noindent Indeed $K_1$ supplies $0$, $K_2$ supplies $-2$, and the calculations
above supply the rest. This also proves the upper bounds in Theorem~\ref{main}.
\begin{cor}
Set $n_2=2$. Given nonnegative integers $a_2,a_4,\ldots,a_{16}$ indexed by
even $q$, every order $N\ge 3+\sum_q a_q n_q$ admits a connected graph
of diameter at most eleven whose complete nonzero rational root multiset
consists of $a_q$ copies of each $-q$.
\end{cor}
\begin{proof}
Take $a_q$ copies of $G_q$, with $G_2=K_2$, and a star on the remaining
$s\ge3$ vertices. The star has polynomial $x((1+x)^{s-1}+x^{s-2})$.
The monic factor in parentheses has constant term one and neither sign of
one is a root. Join all centers into a clique, choosing one endpoint per
$K_2$. Each omitted center is already dominated by its forced leaf. Hence
the joins preserve the product polynomial. Within each piece every vertex
lies within five edges of the center, by breadth-first search in the rows
of Appendix~A. Any two distinct centers are adjacent.
\end{proof}

\lead{Example.} A graph with two copies of the root $-12$ and a simple
root at $-16$, with no other nonzero rational roots, can be obtained at every
order at least $2\cdot28{,}966+69{,}272+3=127{,}207$.

\newpage
\sect{Four lower bounds from the alternating sum}
Assume $D_G(-q)=0$ and $c$ is adjacent to a leaf. If a prime $p$ divides
$q-1$, evaluating \eqref{identity} modulo $p$ kills the first term and gives
\begin{equation}\label{filter}
 0\equiv (-1)^k\prod_i D_{H_i}(-1)^{m_i}\pmod p.
\end{equation}
In particular, some component must have $p\mid D_H(-1)$. This generalizes
the small-component obstruction used for $-8$ in \cite{MA}.
We give a self-contained enumeration so that the lower bounds do not
depend on the completeness of a downloaded graph catalogue.

\begin{lem}\label{extrema}
For connected $H$ of order $h\le9$ the maximum of $|D_H(-1)|$
is given by the second row. The last row counts parent encodings used
to test order $h$, allowing repeated isomorphism classes.
\end{lem}
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$h$&1&2&3&4&5&6&7&8&9\\
\midrule
Maximum&1&1&1&3&3&5&5&7&11\\
Parent rows&--&1&1&2&6&21&133&1,297&21,752\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Start with $K_1$. To extend each stored graph $H$, add one new vertex
with each possible nonempty neighborhood $A\subseteq V(H)$. Every connected
graph of larger order occurs up to relabeling, since removing a leaf of a
spanning tree leaves a connected graph. Relabel by sorting vertices by
closed degree and then by the sorted list of closed degrees in the closed
neighborhood, breaking ties by old index. Keep one copy of each identical
tuple of closed-neighborhood masks. This step only discards graphs linked by
an explicit permutation. Store these tuples up to order eight.

For clarity, let $B(X)$ be the sum of $(-1)^{|S|}$ over sets $S\subseteq X$
that dominate $H$. At each extension the new value is
\[
 D_H(-1)-B(V(H)\setminus A)-P_{H,A}(-1).
\]
Omitting the new vertex requires a dominating set meeting $A$. Choosing it
contributes the negative of the partial count. To compute all values at once,
start two zero arrays. For each set $S$, add its sign to the first array at
$V(H)\setminus N_H[S]$ and, if $S$ dominates, to the second at $S$.
Replace each entry by the sum over all its submasks. The entries at $A$ and
$V(H)\setminus A$ now give the two subtractions. Taking the maximum absolute
value over the extensions gives the displayed row. The full loop is
\texttt{anc/bounds.py}.
\end{proof}
By parity $D_H(-1)$ is never zero. For $q=6,8,12,14$ take respectively
$p=5,7,11,13$. The table and \eqref{filter} force component orders at
least $6,8,9,10$, respectively. Each is attained.

\lead{Where the factor $13$ goes.} In the $q=14$ certificate, rows 39 and 40
use the same ten-vertex graph with $D_H(-1)=13$. At $-14$ its value is
$137{,}845{,}383{,}312$, divisible by $13$ exactly once. Both numerators
are prime to $13$. Only rows 29 and 31 contribute numerator factors of $13$,
one each per copy. Equation~\eqref{root} balances these contributions as
$2166+291+417=2166+708$, with the first $2166$ coming from the leaves.

\newpage
\sect{The remaining three lower bounds}
For $q=4,10,16$ suppose all components have order at most $h=4,6,7$,
respectively. Enumerate all connected $H$ through order $h$ by the
extension rule of Section~4 and all nonempty $A$. Direct evaluation finds
$D_H(-q)\ne0$ throughout. A zero $P_{H,A}(-q)$ could not occur in a witness
since the second term of \eqref{identity} is nonzero. Ignore such choices.
For all other branches, including the singleton, collect the distinct
reduced ratios $a/b=|P_{H,A}(-q)/D_H(-q)|$ different from one.

Write $v(r)=(v_p(r))_p$ for the vector of prime exponents of a positive
rational. By \eqref{root}, a necessary condition for a witness is
\begin{equation}\label{cone}
 v(q)+\sum_{a/b} z_{a/b}\big(v(a)-v(b)\big)=0,\qquad z_{a/b}\ge0 .
\end{equation}
Allowing arbitrary nonnegative real coefficients only weakens this condition.
If all nonzero entries of a coordinate have the same sign, every column
using it must have coefficient zero. Count the fixed vector $v(q)$ in this
test. If it uses such a coordinate the system is already impossible.
Otherwise discard these columns and repeat to stability.

For each remaining prime assign the integer weight $w_p$ in Appendix~B.
Define $W(r)=\sum_p w_p v_p(r)$. The table gives the exact finite checks
of \texttt{anc/prices.py}. Here $\Delta$ is the minimum of $W(a)-W(b)$
over the retained ratios.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$q$&$h$&Initial ratios&Retained&Primes&$\Delta$&$W(q)$\\
\midrule
4&4&26&25&6&0&2\\
10&6&954&655&58&0&1,093\\
16&7&9,734&5,471&247&0&48\\
\bottomrule
\end{tabular}
\end{center}
For instance at $q=4$ the ratio $23/24$ is discarded because $23$ occurs
only in numerators. The weights on $(2,3,5,7,11,19)$ are $(1,2,3,3,4,4)$.
They give $W(4)=2$ and $W(3/4)=0$. The other ratios all have nonnegative
weight as well. Thus the weighted left side of \eqref{cone} is strictly
positive in every case. This proves the lower bounds $5,7,8$ and completes
the proof of Theorem~\ref{main}. \hfill$\square$

\lead{What the bounds measure.} The hypothesis on $c$ is used in both
lower-bound arguments. Without a leaf, omitting $c$ can leave it undominated,
so the second product in \eqref{identity} would need a correction. The table
does not give a lower bound on the size of every graph with the indicated
root beyond the stated class.

\lead{A general test.} For any fixed component cap, the same finite list
of branch ratios can be used to test a target whenever all local $D_H(-q)$
are nonzero. A separating weight proves impossibility. Failure to find one
does not imply existence, since the multiplicities must be integers, at
least one leaf is required, and signs must agree in \eqref{root}.

\newpage
\sect{Computation and reproducibility}
\lead{Finding candidates.} We tabulated partial and complete counts for
small connected graphs. The exploratory search used the NetworkX graph atlas
and McKay's graph lists \cite{M}, as well as one-vertex extensions. Graphs
with large $|D_H(-1)|$ suggested useful extensions for $q=14$. We favored
ratios supported on small primes and, to avoid an unwanted root $-2$,
sometimes required all factors on one side of \eqref{identity} to stay
nonzero there. The final root sieve tests the whole graph.

We used linear and integer optimization to search for multiplicities.
One useful method includes the leaf ratio as a column, looks for a nonnegative
null vector with leaf coordinate one, and then restricts to its support.
On a support with independent nonleaf columns $C$ we solve
$Cu=-v((q-1)/q)$ and $Cy=-v(q)$. Integer values of $k$ for which
$ku+y$ is close to integral suggest candidate counts. The lower-bound
weights were found by searching for a linear functional nonnegative on
the surviving columns and positive on $v(q)$, then clearing denominators.
All final checks use integers or exact fractions.

\lead{Reproducing the proof.} Run the following files in \texttt{anc/} with
Python 3.10 or later. The scripts need only the standard library and the
two supplied JSON files. The data are also printed in Appendices~A and B.
\begin{itemize}
\setlength\itemsep{2pt}
\item \texttt{verify.py} computes the local coefficients by subset enumeration,
checks the signed products, tests the derivatives and sieves all possible roots.
\item \texttt{audit.py} independently recomputes each local polynomial from
\[
 P_{H,A}(x)=\sum_{T\subseteq V(H)\setminus A}(-1)^{|T|}
              (1+x)^{|V(H)\setminus N_H[T]|}.
\]
This is inclusion--exclusion on the vertices left undominated. Taking
$A=\varnothing$ gives $D_H$. The program differentiates the products exactly
and sieves all magnitudes from $1$ to $2n-1$ using different moduli.
\item \texttt{bounds.py} and \texttt{prices.py} perform the two exhaustive
lower-bound checks. Neither reads a graph database.
\end{itemize}
\lead{Provenance.} OpenAI Codex carried out the mathematical exploration,
programming and drafting. The named project initiator has no attributed
proof-checking role. This manuscript has not undergone peer review.

\appendix
\newpage
\sect{Complete graph certificates}
Each line gives the copy count $m$, the attachment mask $A$, and then
the closed-neighborhood masks $N[0],\ldots,N[h-1]$ in vertex order. All
integers are decimal. Bit $j$ has value $2^j$ and represents vertex $j$.
Each copy is disjoint. Join the center to the vertices specified by $A$
in that copy and add $k$ leaves at the center. For example, the first row
below uses $A=3$ and therefore attaches vertices $0$ and $1$.
\par\medskip
\noindent\texttt{\ \ \ \ m\qquad\ A\qquad closed neighborhoods}\par
\begingroup\fontsize{10}{11.7}\selectfont
\noindent\textbf{\color{teal}$q=4$ \quad $k=2$ \quad $n=59$ \quad 6 types}\par
\begin{verbatim}
     2       3      11   7  14  13
     2      10      15   7  15  13
     2       5      19   7  14  28  25
     2       8       3  31  30  14  22
     2      16      27   7  14  29  25
     2       1      29  30  23  11  23
\end{verbatim}
\noindent\textbf{\color{teal}$q=6$ \quad $k=3$ \quad $n=1061$ \quad 12 types}\par
\begin{verbatim}
    17      11      19   7  14  28  25
    14       4      61  14   7  11  17  33
    10      12      61  14   7  11  17  33
    17      26      19  39  14  60  57  58
     5       9      35  39  30  28  60  51
    17       9      35  23  46  28  58  53
     2       2      43   7  62  29  60  53
    15      18      43   7  62  29  60  53
    24       9      39  47  31  30  60  51
    24       2      55  51  61  60  31  47
    17       3      55  47  31  62  61  59
    17      54      63  47  31  63  61  59
\end{verbatim}
\noindent\textbf{\color{teal}$q=8$ \quad $k=21$ \quad $n=712$ \quad 14 types}\par
\begin{verbatim}
     6       6       7   3   5
     9      46      49  22  22  24  31  33
     9       3      27  23  30  29  63  48
     6      34      55  39  47  28  25  39
    12      17      99  71  14  92  56  49  75
    12      41      99 103  14  28 120  51  83
     3      20     209 162  36 200 145 102 105 155
     6       8     209  98 100  40 145 174 199 241
     3      28     177 226 196  72 209  35 222 215
    12      49     177  50 196 200  19  35  76 141
     6     130     241  50 212 232 151 171  77 189
     6     112     113 114 212 232 151 171  79 188
     6     140     233  82 164 201 146  37 203 221
     3      24     117 234 213 170  85 171  87 174
\end{verbatim}
\endgroup
\newpage\noindent{\large\bfseries\color{ink}Appendix A \enspace / \enspace Graph certificates}\par
\noindent\small Columns give copies, attachment mask and closed neighborhoods.\par\medskip
\begingroup\fontsize{9}{9.6}\selectfont
\noindent\textbf{\color{teal}$q=10$ \quad $k=44$ \quad $n=5217$ \quad 32 types}\par
\begin{verbatim}
    79       6       7   3   5
    27       3      11   7  14  13
     1       3      33  34  36  40  48  63
     3      57       3  55  14  12  18  34
     2      48      61  14   7  11  17  33
     9      54      61  14   7  11  17  33
    35       2      31  43  45  15  17  38
    25      33      49  30  30  14  55  49
    49       9      39  47  31  30  60  51
    23      33      15  63  63  47  22  46
    45      10      55  51  61  60  31  47
    45      16      27  23 102   9  19  36  68
     2      18      55   3  45  76  17 101 104
    33      12      47  99  21  25  28  35  66
    12       9       3  55  78  28  26  98 100
    15      41       3  55  78  28  26  98 100
    45      36      19  19  84  56  31 104 100
    10      16      87  43  45  46  17  46  65
    73       9      35  39  30  28 124  51  80
    45       3      97 122  28  14  22  99  99
    13       4      55  19  45  76  19 101 104
    34      34      55  39 111  28  25  39  68
    16      10      43   7 126  29  60  53  68
    27       6      97 118 110  28  26  39  71
    18       1      99 103  14  28 120  51  83
    16       2     101 118  15  28  26  99  99
     2      33      51 127  14  30  59  51  66
    23       2      55  51  61 124  31  47  72
     2       8      31  31  31  47  55 120  96
    17      54      31 111  23  59  93  42  82
    31      48     127  31  47  79  51  53  73
    46      73      55 127 103  58  59  63  70
\end{verbatim}
\noindent\textbf{\color{teal}$q=12$ \quad $k=165$ \quad $n=28966$ \quad 24 types}\par
\begin{verbatim}
    57       1      35  71  94  28  60 113 102
    55       1      43  23  62  61  94 109 112
   121      51     193 194 196 200 144 160  79 191
   263      12     177 210 164  72  19  37  74 135
    13     149     169 146 228  73  18  37  76 135
    76      25     161 322 324 136 144 289  70 153 294
   232       2     417 162 324 328 400 419  76 179 317
   210      17      97 162 324 392 272 291  69 138 316
   100      20      97 162 324 392 272 291  69 138 316
   410     385     225 226 388 392 400 291 323 159 380
    99     264     481 482 228 424 208 303 343 159 363
    76      36     273 290 452 456 273  34 332 140 351
    15     316     337 162  68 392  17 290 325 138 361
   266      21     401  98 292  72 145 422 330 433 485
   223      26     465 418 164  72  17 486 361 423 483
    99     316     305  98 388 392 337  35  82 140 285
     8       9     433 482 388 264  81 419  82 167 303
    51      56     433  98 196 264  17 419 326 421 489
    13      53     497 418 452 328 433  51 205 471 415
   375     120     209 210 228 296 307 444 327 423 504
   176     160     465 466 228 424  51 316 327 143 363
   166     102     305 338 420 200 275  37  74 140 279
    42      11     169 114 484 329 402 295  78 149 316
   123      75     169 114 484 329 402 295  78 149 316
\end{verbatim}
\endgroup
\newpage\noindent{\large\bfseries\color{ink}Appendix A \enspace / \enspace Graph certificates}\par
\noindent\small Columns give copies, attachment mask and closed neighborhoods.\par\medskip
\begingroup\fontsize{10}{11.7}\selectfont
\noindent\textbf{\color{teal}$q=14$ \quad $k=2166$ \quad $n=313438$ \quad 40 types}\par
\begin{verbatim}
  5569       6       7   3   5
  1135       8       3  55  14  12  18  34
  1557      34      55  39  47  28  25  39
   628       1      25  30 102  11  19  36  68
  2670     109      25 122  20  27  31  34  66
   476      72      19 119  94  28 127  50  86
   476      40     113 122 124 110  87  47  95
    80       3     161 162 196 200 208  35 220 223
   417       8     225 226 164 200 208 103 123 159
  1066      16     209 226 100 168  17 238 231 235
  1498      14     113  98 164 200 145 167  75 188
  1790      12     209 210 164  40 211 172  83 183
   456      19     113 210 228 136  83 165  87 174
   462       1     177 210 228 104 211 173  94 183
  2330      13     241  50 212 232 215 235 125 189
   728     160     201 210 164 201 210  36  91 159
  1570      20     249  98 196 249  57 187 207 237
   185      63     321  66 388 392 144 288 195 220 301
  1577      71     449 450 452 456 464 288  95 159 319
   417     128      33  34 452 200 272 419 332 172 372
   975      12     417 418 324  72 272 419  76 419 439
   496     272     161 162 324 328 400 291  76 147 316
  1045     259     289 290 452 456 208  35  92 156 271
   159      17     481 290 196 200 272  35 333 397 467
   129       8     337 418 452 200 145  34 333 158 327
   823     268     465  98 388 392 465 290 339 157 381
   530       6     465 290  36 456 465  38 345 409 475
  1631     176     177 450 452 200 305 305  78 399 438
   291     297     433 482 388 264 209 419 338 183 367
   995      42     305 482 484 456 209 423 350 190 367
   417     156     497 482 164 136 465 359 371 415 499
   417     132     145 146 356 360 339 428 348 163 380
  1289      24     457 466 164  73 402 292  75 407 435
   628      25     297 466 100 393 210  37 342 410 459
   773      49     361 338 420 137 402 101  99 156 279
   636      10     457 498 308 329 406 166 331 179 351
   525      24     233 498 500 457 182 311 335 159 366
  1256       6     473 482 100 345 153 422 463 499 491
  2166      98     433 994 228 904 593 807 342 143 363 570
   708     213     433 994 228 904 593 807 342 143 363 570
\end{verbatim}
\endgroup
\newpage\noindent{\large\bfseries\color{ink}Appendix A \enspace / \enspace Graph certificates}\par
\noindent\small Columns give copies, attachment mask and closed neighborhoods.\par\medskip
\begingroup\fontsize{10}{11.7}\selectfont
\noindent\textbf{\color{teal}$q=16$ \quad $k=160$ \quad $n=69272$ \quad 44 types}\par
\begin{verbatim}
   419      26      19   7  14  12  17
   145       8      29  30  23  11  23
   256      49       3  51  60  12  54  54
    79       8      23  39  15  28  25  34
    57      33      49  30  30  14  55  49
    96     112       9  26 116  11  22  36  68
   132       3      35  67  76  28  88  97 118
    65      67      19  19  44 108  83  44  88
   111      26      51  23  70 104  19 105 108
   118      34      55  39  47  92  25  39  72
   354      38      97 118 110  28  26  39  71
   311      65      39  47  31  30  60 115  96
   178      98     119  71 111  28  25  37  71
   184       2      89 106  60  79 117  54  91
   184      13     113 102  78 124 121  59  95
    48       6     225 162 196 136 144 227 101 191
    52      11     225 162 196 136 144 227 101 191
   145       7     225 226 164 200 144 167  75 191
    48      16     225 226 228 168  80 175  87 175
   763       1      81 162  68  72 145 162  77 178
   354       6     209 226 164 136  17 230  99 175
   163       5     177 226 196 136 209 163  86 191
   604      38     177 226 196  72  17 163 206 231
   378      19     241 162 196 200 241  51  93 159
   132      19     241 226 228 232 241  63  95 159
   247      68     241 242 132 136 211 227 115 191
    30      21     241 242 196 136 211  35 215 223
   338      35     241 242 100 136  19 167 199 235
     9      99     241 242 100 136  19 167 199 235
   185     227     241 242 100 200  19 167  79 171
    31      65     241 242  36 200 243 183  91 187
    31      22      41 210 228 137 210  37 214 222
   511      90     233 210 164 201 210  37 219 223
    31      40     233 146 100 105  18 173 205 227
   345      93     233 210 164 233 146  45 203 223
   169      28      41  50 228 201 210 167  92 188
   976      46      41 178 228 201  82 167  92 174
    48     129      73 242 244 137 182  54 199 222
    48     224     233 242 148 105 118 187 219 231
    63     170     169 242 244  73 118 183 222 231
   185      32      89 242 228 233 147  46 207 222
   163       8     185 210 228  73 179 181 206 247
   132     129     217 106 244 171 213 174  87 189
   247      11     185 234 244 219 221 167 222 255
\end{verbatim}
\endgroup
\newpage
\sect{Separating weights}
Each pair $p/w$ in the following lists denotes prime $p$ with weight $w_p=w$.
Use the lists after the one-sided coordinates have been removed as in
Section~5. The slash is a separator. Zero weights are included.
\par\medskip
\begingroup\fontsize{9}{9.45}\selectfont
\noindent{\bfseries\color{teal}$q=4$\qquad 6 primes}\par
\begin{verbatim}
        2/1         3/2         5/3         7/3        11/4        19/4
\end{verbatim}
\noindent{\bfseries\color{teal}$q=10$\qquad 58 primes}\par
\begin{verbatim}
      2/165       3/891       5/928      7/1121        11/0     13/1536        17/0
    19/1290     23/1538     29/1517        31/0     37/1389     41/2679     43/2578
    47/1769     59/2083        67/0      71/803     73/1775     83/3171     103/844
   113/1781    163/2381    191/3363     197/877    229/2915    251/1538     281/849
    293/631    311/1571    397/4762    439/4927     577/796    593/2049    643/1472
   719/2174    739/2868    761/2429    823/1270    887/2778   1051/2622   1069/2622
  1181/2435   1483/2812   2659/3385   4093/3391   5851/1889   5903/3363   6661/4148
  7591/3806  17713/3752  26573/4762  51749/3671  51949/3671  52489/4927  53117/4927
 53189/4643  53279/4643
\end{verbatim}
\noindent{\bfseries\color{teal}$q=16$\qquad 247 primes}\par
\begin{verbatim}
       2/12         3/5        5/57         7/0        11/2       13/46       17/35
      19/40       23/22        29/0        31/0        37/0       41/68        43/0
       47/0        53/6       59/45       61/33       67/29       71/25       73/17
      79/10        83/0       89/55      97/127      101/84       103/0      107/82
      109/0      113/48     127/162      131/32      137/50      139/74      149/87
     157/63      173/19      179/85      193/16      211/42      229/39      233/81
     241/80      251/57     263/102       269/0      281/10      283/90       293/0
      311/0      331/15       337/0       349/0      359/20       379/0      401/10
    431/106       439/0      443/10       463/0       509/0       547/0      569/65
     577/13      587/82       631/0      653/85       677/0       733/1       739/0
     751/39     769/120      809/27       811/0       829/0      853/24     859/132
     907/83     1049/84    1093/162    1109/102      1181/0     1223/39    1277/102
   1499/150    1531/102      1549/8     1583/60     1601/35    1607/122     1657/56
    1709/45    1759/122     1831/78      1847/0     2341/65    2417/150    2459/114
     2531/0      2539/0     2659/57      2707/0     2711/57     2969/24     3119/30
    3181/44     3257/18     3359/48     3389/90     3391/90     3529/60     3637/56
    3709/55    3947/162    4211/150    4219/162     4261/65    4271/133    4423/109
    4441/27    4733/109     4759/40     5059/71     5107/54     5273/60     5297/92
    5431/29     5563/36    5783/162      5843/2     6389/32     6421/32      6449/0
    6653/50    7829/136     8521/24    9011/122     9157/67     9629/50   11197/134
    12011/0    12553/78    12577/67   12611/115   13171/162   14479/124     14779/0
   14831/79   15383/114   15773/162   16493/132    17117/53   18043/114   18443/141
   20857/54    22147/40    23753/90    23857/78    23873/78   24571/132   26497/116
  28211/162    29027/92    35149/74    35171/44   39551/112    40423/60    41887/85
   44129/52    44491/84    44519/72    44549/56   47041/102   47459/102   47491/102
  47699/102   50849/120    51599/98   67607/140   69341/148    73847/77    74177/94
   74197/92   75223/125    76819/88    83477/78  100741/144   111263/87   111373/85
 128657/162  150439/137   166841/90   166849/90  172343/150  174389/129  177979/110
 184117/150  215921/162   221471/77   222601/97  227407/150  237301/127   260441/94
 329167/102   332303/70  332317/102  333787/102  333803/102   333997/90  341311/162
 344671/162  381383/138  664441/114  664619/114  664621/114   665069/84  667351/114
 667379/114  667559/114  667561/114  667801/114  667829/114  668009/102  668221/102
 708751/132  708959/132  712319/132  762959/150  763471/150  971651/160 1503767/120
3560411/145 5342377/150 10473121/152 10630801/162 10631041/162 10631281/162 10634641/162
10637969/162 10641569/162 10678529/162 10678709/162 10678711/162 10678769/162 10681441/162
10681921/162 10684561/150
\end{verbatim}
\endgroup
\end{document}